\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx}
\usepackage[numbers]{natbib}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Sharp spectral-spread bounds for changes in Ritz values},
  pdfauthor={Yiheng Fang}
}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\usepackage[noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\title{Sharp spectral-spread bounds\\for changes in Ritz values}
\author{Yiheng Fang\\[4pt]\small New York University\\[-1pt]\small \texttt{yf2617@nyu.edu}}
\date{November 2026}

\begin{document}
\maketitle

\begin{abstract}
When a trial subspace approximates an invariant subspace associated with
interior eigenvalues, its Ritz values can move in both directions. We
give a sharp bound on the sum of any prescribed number of the largest
absolute changes. For two equal-dimensional subspaces of a finite-dimensional
Hermitian problem, assume that one subspace is invariant under the
compression to their sum. Then the vector of absolute differences of
the ordered Ritz values is weakly majorized by the entrywise product of
the spectral spread of that compression and the squared sines of the
principal angles, both in decreasing order. This proves equation (2.4)
of Conjecture 2.1 of A. V. Knyazev and M. E. Argentati (\emph{Rayleigh--Ritz
majorization error bounds with applications to FEM}, SIAM J. Matrix
Anal. Appl., 31 (2010), pp.~1521--1537) in finite dimensions.
Every partial sum can attain equality simultaneously for any prescribed
angle profile and spread entries paired with positive angles. The
proof transports Ritz flags and combines the two signs in a single
trace inequality.
\end{abstract}

\vspace{4pt}
{\small
}

\section{Introduction}\label{sec:intro}

The Rayleigh--Ritz method approximates eigenvalues by compressing a
Hermitian operator to a trial subspace. For an interior cluster, some
of the ordered Ritz values can overshoot their targets while others
undershoot. We bound each leading sum of absolute errors by a sum of
opposing spectral gaps weighted by squared sines of the principal
angles. The gaps come from the compression to the sum of the two
subspaces.

Let $A$ be Hermitian on a finite-dimensional complex inner-product
space. Let $\mathcal X$ and $\mathcal Y$ have the same dimension $k\geq
1$, and let $X$ and $Y$ be isometries onto them. For a subspace
$\mathcal L$, write $P_{\mathcal L}$ for its orthogonal projection.
Set $\mathcal Z=\mathcal X+\mathcal Y$, $d=\dim\mathcal Z$, and
$M=P_{\mathcal Z}A|_{\mathcal Z}$. For a Hermitian operator $H$,
write $\lambda(H)$ for its decreasing eigenvalue list with multiplicities.
Write $\Delta_i=\lambda_i(X^*AX)-\lambda_i(Y^*AY)$ and
$\mu_i=\lambda_i(M)$. Define
\begin{equation}\label{eq:data}
  g_i=
  \begin{cases}
    \mu_i-\mu_{d+1-i}, & 1\leq i\leq\min(k,\lfloor d/2\rfloor),\\
    0, & \lfloor d/2\rfloor<i\leq k.
  \end{cases}
\end{equation}
Thus $g$ is the positive-side spectral spread of $M$, truncated or
zero-padded to length $k$. Order the principal angles as
$\pi/2\geq\theta_1\geq\cdots\geq\theta_k\geq0$, so their cosines
are the singular values of $X^*Y$ in increasing order. Put
$t_i=\sin^2\theta_i$ and $r=\#\{i:t_i>0\}$. For a real vector $a$,
$a^\downarrow$ denotes its decreasing rearrangement. We write
$a\prec_w b$ if every leading partial sum of $a^\downarrow$ is at
most the corresponding sum of $b^\downarrow$ and $a\prec b$ if,
in addition, the totals agree.

\begin{theorem}\label{thm:main}
  If $M\mathcal X\subseteq\mathcal X$, then, for each $1\leq m\leq k$,
  \begin{equation}\label{eq:main}
    \sum_{i=1}^m |\Delta|^\downarrow_i
    \leq \sum_{i=1}^m g_i\sin^2\theta_i .
  \end{equation}
  Given any such angle profile and any nonincreasing nonnegative list
  $\gamma_1,\ldots,\gamma_r$, there is an example with
  $g_i=\gamma_i$ for $1\leq i\leq r$ and equality for every $m$.
\end{theorem}

Knyazev and Argentati \cite[Theorem 2.1, equation (2.2)]{KA2010}
proved a squared-sine bound for arbitrary invariant subspaces with
the scalar spread $\mu_1-\mu_d$ in each entry. They obtained the
vector-spread bound for the subspace associated with the $k$ largest
eigenvalues in \cite[Theorem 2.2]{KA2010}. Applying that result to the
negative operator covers the $k$ smallest eigenvalues. For an arbitrary invariant subspace, Massey, Stojanoff, and Z\'arate
\cite[Theorem 3.4(2)]{MSZ2021} established the vector-spread bound with
weights $\theta_i^2$ on applying their theorem to $M$ (following their
acute-angle estimate \cite[Theorem 3.13]{MSZ2020} and the mixed-type
residual bounds of Knyazev and Zhu \cite{KnyazevZhu2017}).
\Cref{thm:main} gives the squared-sine weights proposed in
\cite[Conjecture 2.1, equation (2.4)]{KA2010}. The gain over the
squared-angle estimate is at finite angles. A partial sum on its
right-hand side decreases strictly whenever it includes an index
with $\theta_i>0$ and $g_i>0$. The equality assertion extends the
equal-angle example in \cite[Example 3.7]{MSZ2021} to arbitrary angle
profiles and prescribed spread entries on the positive-angle indices.
Related recent developments in Rayleigh--Ritz error analysis include
majorization-based cluster-robust bounds for block eigensolvers
\cite{ZhouArgentatiKnyazevNeymeyr2023}, nonlinear Rayleigh--Ritz
convergence theory \cite{JiaZheng2025}, finite-precision approximate
Ritz-value guarantees \cite{BanksGarzaVargasSrivastava2025}, and sharp
residual-based bounds for subspace methods \cite{HaasNakatsukasa2026}.

The proof selects Ritz indices of both signs and transports their
spectral flags between the two subspaces. This gives a trace comparison
for each sign. Invariance allows us to combine the comparisons using
the diagonal blocks of the corresponding projection differences.
Each pair of diagonal blocks has matching nonzero spectra up to sign.
This lets us bound both spectral tails of the combined operator by the
same squared-sine list, even when the subspaces used in the two trace
comparisons overlap. The resulting signed majorization uses standard
majorization and pinching principles \cite{Bhatia1997} together with the
signed concatenation ideas developed in
\cite[sections 4.2 and 4.3.1]{KA2010}.

\section{Trace comparison for selected indices}\label{sec:flags}

We use a transported form of the variational principle for selected
eigenvalue sums due to Wielandt \cite{Wielandt1955} (see also
\cite{HelmkeRosenthal1995}). The proof below
constructs the required subspaces directly.

\begin{lemma}\label{lem:flags}
  Let $\mathcal U,\mathcal U'$ be $k$-dimensional subspaces of a
  finite-dimensional inner-product space on which $M$ is Hermitian.
  Let $R:\mathcal U\to\mathcal U'$ be a linear isomorphism and let
  $\alpha,\alpha'$ be the decreasing Ritz lists of $M$ on the two
  subspaces, respectively. Given $1\leq i_1<\cdots<i_m\leq k$, there is
  an $m$-dimensional subspace $\mathcal L\subseteq\mathcal U$ such that
  \begin{equation}\label{eq:flag-trace}
    \sum_{j=1}^m(\alpha_{i_j}-\alpha'_{i_j})
    \leq \tr\bigl(M(P_{\mathcal L}-P_{R\mathcal L})\bigr).
  \end{equation}
\end{lemma}

\begin{proof}
  In $\mathcal U$ let $\mathcal F_i$ be spanned by the first $i$
  vectors of an ordered Ritz eigenbasis. In $\mathcal U'$ let
  $e_1,\ldots,e_k$ be an ordered Ritz eigenbasis and set
  $\mathcal G_i=\operatorname{span}(e_i,\ldots,e_k)$.
  We first construct an $m$-dimensional $\mathcal W\subseteq\mathcal U'$
  satisfying
  \begin{equation}\label{eq:incidences}
    \dim(\mathcal W\cap R\mathcal F_{i_j})\geq j,\qquad
    \dim(\mathcal W\cap\mathcal G_{i_j})\geq m-j+1
    \quad(1\leq j\leq m).
  \end{equation}
  Choose a basis $f_1,\ldots,f_k$ of $\mathcal U'$ such that the first
  $i$ vectors span $R\mathcal F_i$. For real $\delta$ define
  $\mathcal F'_i(\delta)=\operatorname{span}(f_1+\delta e_1,\ldots,
  f_i+\delta e_i)$, and let $\mathcal F'_0(\delta)=\{0\}$.
  For $1\leq \ell\leq k$, the leading $\ell$-by-$\ell$ minor of the
  perturbed basis matrix in the $e$-coordinates is a monic polynomial
  in $\delta$ of degree $\ell$. Take a sequence $\delta\to0$ avoiding
  the roots of all these polynomials.
  Along this sequence $\mathcal F'_{i-1}(\delta)\cap\mathcal G_i=\{0\}$.
  Also, $\mathcal F'_i(\delta)\cap\mathcal G_i$ contains a nonzero vector
  by the dimension formula. For each selected $i$, choose such a
  vector $w_i$. It lies outside $\mathcal F'_{i-1}(\delta)$, which
  contains the previously selected vectors. The vectors are therefore
  independent. Their span satisfies the two inequalities in
  \eqref{eq:incidences} with $\mathcal F'_{i_j}(\delta)$ in place of
  $R\mathcal F_{i_j}$, using the first $j$ and last $m-j+1$ selected
  vectors, respectively.

  The orthogonal projections onto these spans admit a convergent
  subsequence because the Hermitian idempotents of trace $m$ form a
  compact set. The limit is $P_{\mathcal W}$ for an $m$-dimensional
  subspace $\mathcal W$. The projections onto
  $\mathcal F'_i(\delta)$ converge to $P_{R\mathcal F_i}$ by the
  full-column-rank projection formula $K(K^*K)^{-1}K^*$.

  The identity
  \mbox{$\dim(\mathcal E\cap\mathcal F)=\dim\mathcal E-
  \rank((I-P_{\mathcal F})P_{\mathcal E})$}
  and closedness of rank upper bounds show that the two intersection
  inequalities persist in the limit. This proves \eqref{eq:incidences}.

  Take $\mathcal L=R^{-1}\mathcal W$. Its intersection with
  $\mathcal F_{i_j}$ has dimension at least $j$, and every unit vector
  there has Rayleigh quotient at least $\alpha_{i_j}$. The max--min
  characterization gives the same lower bound on the $j$th Ritz value
  on $\mathcal L$. In $\mathcal W\cap\mathcal G_{i_j}$, every unit
  vector has Rayleigh quotient at most $\alpha'_{i_j}$. Its dimension
  is at least $m-j+1$, so the min--max characterization bounds the
  $j$th Ritz value on $\mathcal W$ from above by $\alpha'_{i_j}$.
  Summing the bounds and subtracting proves \eqref{eq:flag-trace}, since the
  sum of the Ritz values on any subspace is the trace of $M$ against
  its orthogonal projection.
\end{proof}

\section{Proof of the spectral-spread bound}\label{sec:proof}

\subsection{Principal coordinates and signed trace bounds}
\label{sec:coordinates}

The singular value decomposition of $X^*Y$ gives orthonormal bases
$x_i$ and $y_i$ with $\langle x_i,y_j\rangle=\delta_{ij}\cos\theta_i$.
For $i>r$, $y_i=x_i$. For $i\leq r$, define
$z_i=(y_i-\cos\theta_i\,x_i)/\sin\theta_i$.
The inner product identities make the $z_i$ orthonormal and
perpendicular to $\mathcal X$. They span $\mathcal V=\mathcal
Z\ominus\mathcal X$ because each $y_i$ lies in $\mathcal
X+\operatorname{span}(z_1,\ldots,z_r)$ and each $z_i$ lies in
$\mathcal Z$. In particular, $d=k+r$, so $r\leq\lfloor d/2\rfloor$.
With $Q=P_{\mathcal V}$, let $T=QP_{\mathcal Y}Q|_{\mathcal V}$.
In the $z_i$ basis, $T=\diag(t_1,\ldots,t_r)$.

Both Ritz lists of $A$ agree with those of $M$ on the respective
subspaces. The hypothesis makes $M$ block diagonal on $\mathcal X
\oplus\mathcal V$. For $r=0$ the subspaces coincide and the bound
is immediate. For now assume $\theta_1<\pi/2$, so
$R=P_{\mathcal X}|_{\mathcal Y}:\mathcal Y\to\mathcal X$ is invertible.

Fix an $m$-element index set $I$. Partition it into $I_+$, where
$\Delta_i\geq0$, and $I_-$, where $\Delta_i<0$. Write $m_\pm=|I_\pm|$.
Apply \cref{lem:flags} with $R^{-1}$ for $I_+$ and $R$ for $I_-$.
We obtain $\mathcal W_\pm\subseteq\mathcal Y$ of dimensions $m_\pm$
and their images $\mathcal L_\pm=P_{\mathcal X}\mathcal W_\pm$ such that
\begin{equation}\label{eq:signs}
  \begin{aligned}
    \sum_{i\in I_+}\Delta_i
      &\leq \tr\bigl(M(P_{\mathcal L_+}-P_{\mathcal W_+})\bigr),\\
    -\sum_{i\in I_-}\Delta_i
      &\leq \tr\bigl(M(P_{\mathcal W_-}-P_{\mathcal L_-})\bigr).
  \end{aligned}
\end{equation}
An empty index set gives zero subspaces. The comparisons are made
independently.

\subsection{Joint control of the spectral tails}\label{sec:tails}

For either pair $(\mathcal L,\mathcal W)=(\mathcal L_\pm,\mathcal W_\pm)$,
take an isometry $J$ onto $\mathcal W$ and put $U=P_{\mathcal X}J$
and $V=QJ$. Then $U^*U+V^*V=I$ and $U$ is injective with range
$\mathcal L$. Relative to $\mathcal X\oplus\mathcal V$, the diagonal
blocks of $P_{\mathcal L}-P_{\mathcal W}$ are $E$ and $-F$, where
\begin{equation}\label{eq:defects}
  E=P_{\mathcal L}|_{\mathcal X}-UU^*,\qquad F=VV^* .
\end{equation}
On $\mathcal L$, the eigenvalues of $E$ are those of
$I-U^*U=V^*V$ by the singular value decomposition of $U$.
On $\mathcal X\ominus\mathcal L$, $E$ vanishes. Thus $E$ and $F$
are positive semidefinite with the same nonzero eigenvalues, and
each has rank at most $\dim\mathcal W$. Also $F\preceq T$ by
compressing $P_{\mathcal W}\preceq P_{\mathcal Y}$ to $\mathcal V$.
Here $\preceq$ denotes the positive semidefinite order.

Because $M$ is block diagonal, adding the right-hand sides of
\eqref{eq:signs} gives $\tr(MD)$ with
\begin{equation}\label{eq:joint}
  D=(E_+-E_-)\oplus(F_--F_+),\qquad \tr D=0 .
\end{equation}
The trace equality follows from $\tr E_\pm=\tr F_\pm$.
Positivity and $F_-\preceq T$ give the bounds
\begin{equation}\label{eq:upper-bounds}
  D\preceq E_+\oplus(T-F_+),\qquad D\preceq E_+\oplus F_- .
\end{equation}
We first use the angle information in the former and then the rank
information in the latter.

For a Hermitian $H$, the sum of its $j$ largest eigenvalues is the
maximum of $\tr(HP)$ over orthogonal projections $P$ of rank $j$.
Indeed, in an eigenbasis of $H$ the diagonal entries of $P$ lie
in $[0,1]$ and sum to $j$. Their inner product with the decreasing
eigenvalue list is at most the sum of its first $j$ entries, which
the leading spectral projection attains. In particular, if $F,G$ are
positive semidefinite operators on $\mathcal V$, the eigenvalue list
of $F\oplus G$ is majorized by that of $F+G$ padded with $r$ zeros.
To see this, let $K=[F^{1/2}\ \ G^{1/2}]$, so $K^*K$ has the padded
spectrum because $KK^*=F+G$. The diagonal blocks of $K^*K$ are
$F$ and $G$. For each $j$, take an orthogonal projection onto
$j$ leading eigenvectors of $F\oplus G$ chosen from the two
block-supported eigenbases. The trace against $K^*K$ equals
the desired partial sum of $\lambda(F\oplus G)$, so the trace
maximum gives the inequality. The totals agree by taking the trace.

The first upper bound in \eqref{eq:upper-bounds} has the spectrum of
$F_+\oplus(T-F_+)$ padded with $k-r$ zeros, by \eqref{eq:defects}.
Its eigenvalue partial sums are therefore at most those of $T$
padded with $k$ zeros. The second upper bound in
\eqref{eq:upper-bounds} has rank at most $m_++m_-=m$. By min--max,
each eigenvalue of $D$ lies below the corresponding eigenvalue of
each upper bound. Both upper bounds are positive semidefinite, so
$D$ has at most $m$ positive eigenvalues, and the sum of the largest $j$
positive parts of its eigenvalues is at most
$\sum_{i=1}^{\min(j,m,r)}t_i$. Indeed, one need only compare the first
$\min(j,m)$ positive parts to the first upper bound. Interchanging
$+$ and $-$ proves the same estimate for $-D$.

Set $h=\min(m,r)$ and define the decreasing vector
\begin{equation}\label{eq:signed-vector}
  v=(t_1,\ldots,t_h,\underbrace{0,\ldots,0}_{d-2h},-t_h,\ldots,-t_1).
\end{equation}
Its $j$th partial sum is $\sum_{i=1}^{\min(j,d-j,h)}t_i$.
For $j\leq d/2$ the estimate for $D$ bounds its eigenvalue partial
sum by that of $v$. For $j>d/2$, trace zero makes the sum of the
first $j$ eigenvalues of $D$ equal to the sum of the first $d-j$
eigenvalues of $-D$. This has the required bound by the estimate
for $-D$. Both lists sum to zero, so $\lambda(D)\prec v$.

\subsection{Trace estimate, endpoints, and equality}\label{sec:finish}

Write $\eta=\lambda(D)$ and let $P_j$ project onto the first $j$
vectors in an ordered eigenbasis of $D$. Then
$D=\eta_d I+\sum_{j=1}^{d-1}(\eta_j-\eta_{j+1})P_j$.
The trace maximum applied to $M$ gives
$\tr(MD)\leq\sum_{i=1}^d\mu_i\eta_i$. By summation by parts,
\[
  \sum_{i=1}^d\mu_i(v_i-\eta_i)
    =\sum_{j=1}^{d-1}(\mu_j-\mu_{j+1})
      \sum_{i=1}^j(v_i-\eta_i)\geq0 .
\]
Consequently,
\begin{equation}\label{eq:trace-end}
  \tr(MD)\leq\sum_{i=1}^d\mu_i v_i
    =\sum_{i=1}^h(\mu_i-\mu_{d+1-i})t_i
    =\sum_{i=1}^m g_it_i .
\end{equation}
Combining \eqref{eq:signs} and \eqref{eq:trace-end} bounds
$\sum_{i\in I}|\Delta_i|$. Maximizing over the $m$-element sets $I$
gives \eqref{eq:main}.

If there are right angles, replace each $\pi/2$ by $\pi/2-\varepsilon$
in the principal coordinates and let $\varepsilon$ decrease to zero.
For sufficiently small $\varepsilon>0$ the replacement keeps the
angle order and all previously positive angles positive. The sum space
remains $\mathcal Z$, so $M$ and its spread are fixed. The new Ritz
matrix on the perturbed trial subspace converges in operator norm to
the original one. Its ordered eigenvalues converge, since min--max
bounds the change in each ordered eigenvalue by the operator norm of
the matrix difference. The maximum of the finitely many absolute
index sums is continuous, as is the right-hand side of
\eqref{eq:main}. This proves the bound at right angles.

For simultaneous equality, use the same principal-coordinate
construction in dimension $k+r$ with the prescribed angles. Set
$A=M=0_{\mathcal X}\oplus\diag(-\gamma_1,\ldots,-\gamma_r)$
on $\mathcal X\oplus\mathcal V$. The $k$ zero entries from $\mathcal
X$ and $k\geq r$ ensure that $g_i=\gamma_i$ for $1\leq i\leq r$.
The Ritz matrix on $\mathcal X$ vanishes. On $\mathcal Y$ it has
diagonal entries $-\gamma_i t_i$ for $i\leq r$ and zero thereafter.
Since $\gamma_i$ and $t_i$ are nonnegative and decreasing, the
decreasing absolute error list is
$(\gamma_1t_1,\ldots,\gamma_rt_r,0,\ldots,0)$.
This attains equality for every $m$ in \eqref{eq:main}. If $r=0$,
take $A=0$.

To illustrate the mixed-sign interior case where the joint estimate in
\cref{sec:tails} is essential, take $k=2$, $d=4$,
$M=\diag(5,-4)\oplus\diag(-5,6)$ with $\mathcal X$ the first block, and
principal angles with $\sin^2\theta_1=1/2$ ($\theta_1=\pi/4$) and
$\sin^2\theta_2=1/4$ ($\theta_2=\pi/6$). Here $\mu=(6,5,-4,-5)$ and the
spectral spread is $g=(11,9)$. The Ritz values are $(5,-4)$ on
$\mathcal X$ and $(0,-3/2)$ on $\mathcal Y$, giving signed changes
$\Delta=(5,-5/2)$ of both signs and ordered absolute partial sums $5$
and $15/2=7.5$. \Cref{thm:main} yields the leading bounds
$11/2=5.5$ and $31/4=7.75$, improving both the scalar-diameter bound
\cite[Theorem 2.1]{KA2010} ($5.5$ and $33/4=8.25$) and the
squared-angle bound \cite[Theorem 3.4(2)]{MSZ2021} ($11\pi^2/16\approx
6.79$ and $15\pi^2/16\approx 9.25$).

\section{Scope of the bound}\label{sec:scope}

The condition $M\mathcal X\subseteq\mathcal X$ is equivalent to
$P_{\mathcal V}A|_{\mathcal X}=0$. Thus $A\mathcal X\subseteq
\mathcal X$ suffices, and components of $A\mathcal X$ orthogonal to
$\mathcal Z$ have no effect on the estimate. If either subspace is
invariant for $M$, the theorem applies by symmetry and implies the
corresponding sine estimate because $\sin^2\theta_i\leq\sin\theta_i$.
The unrestricted sine inequality in
\cite[Conjecture 2.1, equation (2.3)]{KA2010} concerns pairs with
neither subspace assumed invariant. In that setting the
off-diagonal blocks of $M$ enter the trace comparison
\eqref{eq:signs}, which is why the reduction to \eqref{eq:joint}
uses invariance.

\section*{Data and code availability}
This paper is a theoretical mathematical proof; no empirical datasets were generated or analyzed.

\bibliographystyle{plain}
\begingroup
\raggedright
\bibliography{refs}
\endgroup
\end{document}